\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,mathtools,booktabs,needspace}
\usepackage{tikz}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.2in,textheight=9.1in,centering]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Quadratic Module Categories and Quantum Permutation Reconstruction},
  pdfauthor={Ce Shen},pdfkeywords={fusion category, rank-two module category,
  Frobenius-Perron dimension, quantum permutation group, Haagerup-Izumi fusion rules},
  pdfsubject={Reconstruction from a rank-two module category}}
\usepackage{bookmark}

\newtheorem{major}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\K}{\mathcal K}
\newcommand{\iHom}{\underline{\mathrm{Hom}}}
\newcommand{\HH}{\mathcal H_{\Gamma}}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{id}}
\newcommand{\vct}{\mathrm{Vec}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\Zr}{Z_{\mathrm r}}
\newcommand{\Zl}{Z_{\mathrm l}}
\DeclareMathOperator{\FP}{FPdim}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}
\newcommand{\Maps}{\Hom_{\alg}}
\newcommand{\iEnd}{\underline{\mathrm{End}}}
\newcommand{\cat}[1]{\langle #1\rangle}

\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    {\small\scshape\authors\par}
    \vspace{4pt}
    \footnotesize
    \def\address##1##2{##2\par}
    \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}
    \addresses
  \end{center}
  \global\let\addresses\@empty
}
\makeatother

\title[Quadratic Module Categories and Reconstruction]{Quadratic Module Categories and\\ Quantum Permutation Reconstruction}
\author[Ce Shen]{\href{https://orcid.org/0000-0002-3549-1757}{Ce Shen}}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 17, 2026}

\begin{document}

\begin{abstract}
Let $X$ act on the two simples of a module category over a complex
fusion category $\D$ by $Xs\simeq r$ and $Xr\simeq s\oplus r^{\oplus m}$,
with $m\ge1$. Put $\alpha=\FP(\D)/(1+\FP(X)^2)$. If $X$ is
self-dual and $\alpha$ is integral, then $\D$ admits a spherical
structure, even when $X$ does not generate $\D$.

Now fix a connected separable algebra $A=\one\oplus X$. One left
$A$-action on $r$ gives a dimension identity. If $X$ generates $\D$,
this forces $\alpha$ to be $m$, $2m$ or at least $3m$. If in addition
$\alpha$ is integral, we reconstruct the integral subcategory as the
comodules of a finite-dimensional Hopf algebra.
It coacts on a semisimple algebra of dimension $m$ whose Wedderburn
blocks are determined by the restriction matrix. When all $m$ actions
occur, we obtain a transitive quantum permutation action on $m$
points. Under this hypothesis the action is classical and regular
at $\alpha=m$, and for odd $m$ this minimum characterizes the
Haagerup--Izumi fusion rules.
\end{abstract}

\maketitle

\section{Introduction and main results}
How much of a fusion category can one recover from its action on
two simple objects? A rank-one module category is equivalent to
$\vct$, so its action gives a fiber functor. This reconstructs
the acting category as the comodules of a finite-dimensional Hopf
algebra \cite[Theorem 5.3.12]{EGNO}. In rank two, which subcategory
still admits a fiber functor? How does it control the remaining fusion rules?

Let $\D$ be a complex fusion category and $\M$ a finite semisimple
left $\D$-module category with simple objects $s,r$ up to isomorphism.
We study an object $X\in\D$ acting by
\begin{equation}\label{eq:actionX}
 Xs\simeq r,\qquad Xr\simeq s\oplus r^{\oplus m},\qquad
 N_X=\begin{pmatrix}0&1\\1&m\end{pmatrix},\qquad m\ge1 .
\end{equation}
The columns of $N_X$ give the multiplicities in $Xs$ and $Xr$
in the order $(s,r)$. This action arises at the irrational endpoint
of the sharp bound for algebra maps \cite[Corollary 3.3]{EH}.
The relation $N_X^2=I+mN_X$
determines the Frobenius--Perron dimension of $X$ but leaves open
how $X^2$ decomposes in $\D$.

Every integral simple sends $s$ to a sum of copies of $s$. This
rank-one action supplies a fiber functor on the integral subcategory.
If the normalized dimension below is integral, every remaining simple
is $X$ times an integral simple.

In this case, if $X$ generates $\D$, one left action of a connected
separable algebra $\one\oplus X$ on $r$ yields a Hopf coaction on a
semisimple algebra of dimension $m$. Its scalar blocks count the
left actions. With $m$ actions the algebra is $\CC^m$, giving a transitive
quantum permutation action. At minimum dimension it is classical and regular,
yielding the Haagerup--Izumi fusion rules in odd order.

We write $|\cdot|$ for Frobenius--Perron dimension on objects. Set
\[
 t=|X|=\frac{m+\sqrt{m^2+4}}2,\qquad
 \alpha=\frac{\FP(\D)}{1+t^2}=\bigl|\iEnd_{\M}(s)\bigr|.
\]
Section~\ref{sub:ends} proves the last equality. Table~\ref{tab:four}
shows how the same action can give different fusion rules and
different values of $\alpha$.

\begin{table}[!ht]
\caption{Two realizations of \eqref{eq:actionX} at $m=4$.
Section~\ref{sub:four} compares their reconstructed algebras.}
\label{tab:four}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
 & Generalized Haagerup for $C_2^2$ & $4442$ even part \\
\midrule
$N_X$ & $\left(\begin{smallmatrix}0&1\\1&4\end{smallmatrix}\right)$
      & $\left(\begin{smallmatrix}0&1\\1&4\end{smallmatrix}\right)$ \\
$t$ & $2+\sqrt5$ & $2+\sqrt5$ \\
Length of $X^2$ & $5$ & $3$ \\
$\alpha$ & $4$ & $12$ \\
\bottomrule
\end{tabular*}
\end{table}

Write $\cat{X}$ for the fusion subcategory generated by $X$ and
$\K$ for the full subcategory on sums of simples of integral
Frobenius--Perron dimension. We assume no braiding, pivotal structure
or unitarity.

\subsection{The dimension identity}
For the results on algebra actions, fix a connected separable
algebra $A=\one\oplus X$. We distinguish the multiplicity
$m=[Xr:r]$ from the number $n$ of distinct left $A$-actions on $r$.
One has $n\le m$ by Lemma~\ref{lem:columns}. At the irrational
endpoint of \cite{EH}, the algebra map count equals both numbers,
so $n=m$ (Section~\ref{sub:endpoint}).

Consider the internal Homs
\[
 R=\iEnd_{\M}(s),\qquad H=\iHom_{\M}(r,s),\qquad
 |R|=\alpha,\quad |H|=t\alpha .
\]
Let $P$ denote $r$ equipped with one of the left $A$-actions.
Precomposition gives $H$ a right $A$-action. Write $H_P$ for the
resulting object of $\D_A$, the category of right $A$-modules in $\D$.

\begin{major}[Global dimension identity and gaps]\label{main:A}
For any such $P$ one has
\begin{equation}\label{eq:mainidentity}
 \alpha=m\underbrace{\dim\End_{\D_A}(H_P)}_{e}
       +(1+t^{-1})\underbrace{\dim\Hom_{\D}(R,H)}_{c}.
\end{equation}
The integers $e,c$ are independent of $P$. One has $\alpha=m$
exactly when $H_P$ is simple, and otherwise $\alpha\ge2m$.
If $\D=\cat{X}$, then $e=2$ implies $c=0$, so
\[
 \alpha\in\{m,2m\}\cup[3m,\infty).
\]
\end{major}

Writing $[V:Y]$ for the multiplicity of a simple $Y$ in $V$, we have
\[
 e=\sum_{W\in\Irr(\D_A)}[H_P:W]^2,\qquad
 c=\sum_{Y\in\Irr(\D)}[R:Y][H:Y].
\]
Thus $e=1$ means that $H_P$ is simple, and $c=0$ means that $R$
and $H$ have no common simple constituent. Since $1+t^{-1}$ is
irrational, this disjointness is equivalent to $\alpha\in\ZZ$,
in which case $\alpha=me$. Equivalently, every simple of $\D$
has Frobenius--Perron dimension in $\ZZ\cup t\ZZ$
(Lemma~\ref{lem:coords} and Proposition~\ref{prop:identity}).

\begin{table}[!ht]
\caption{Hypotheses beyond \eqref{eq:actionX}. Rows involving $n$
assume a fixed connected separable algebra $A=\one\oplus X$.}\label{tab:scope}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Hypotheses & Conclusion & Result \\
\midrule
$n\ge1$ & Dimension identity and first gap & Theorem~\ref{main:A} \\
$n\ge1$, $\D=\cat{X}$ & Second gap & Theorem~\ref{main:A} \\
$X\simeq X^*$, $\alpha\in\ZZ$ & Automatic sphericality & Theorem~\ref{main:B} \\
$n\ge1$, $\D=\cat{X}$, $\alpha\in\ZZ$ & Integral sector and algebra & Theorem~\ref{main:C} \\
$n=m$, $\D=\cat{X}$, $\alpha\in\ZZ$ & Quantum permutation action & Theorem~\ref{main:D} \\
$n\ge1$, $\alpha=m$ & $\D=\cat{X}$ and $Q\simeq R$ & Theorem~\ref{main:E}(i) \\
$n=m$, $\alpha=m$ & Regular group action & Theorem~\ref{main:E}(ii) \\
$n=m$, $\alpha=m$, $m$ odd & Haagerup--Izumi fusion rules & Theorem~\ref{main:E}(iii) \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Spherical dimensions}
As Table~\ref{tab:scope} shows, $X$ need not generate $\D$ for
the next result. We assume no algebra structure on $\one\oplus X$
and no left $A$-action on $r$.

\begin{major}[Automatic sphericality]\label{main:B}
Suppose \eqref{eq:actionX} holds, $X\simeq X^*$ and $\alpha\in\ZZ$.
Then $\D$ admits a spherical structure for which
$x=\dim(X)$ satisfies $x^2=1+mx$ and
\[
 \dim(Y)=|Y|\quad(Y\in\K),\qquad
 \dim(\D)=\alpha(1+x^2).
\]
\end{major}

\subsection{Reconstruction from the restriction matrix}
Let $F$ record the restrictions of simple left $A$-modules in $\M$
to $\M$, with rows indexed by $s,r$. By Lemma~\ref{lem:columns},
up to column permutation,
\[
 F=\begin{pmatrix}1&0&\cdots&0\\1&d_1&\cdots&d_k\end{pmatrix},
 \qquad \sum_j d_j^2=m,\qquad n=\#\{j:d_j=1\}.
\]
The number $n$ counts the scalar blocks of a semisimple algebra.
The full matrix $F$ determines the size of every block.
We write $\Maps$ for unital algebra maps.

\begin{major}[Integral-sector and algebra reconstruction]\label{main:C}
Suppose $\D=\cat{X}$, $n\ge1$ and $\alpha\in\ZZ$.

\smallskip\noindent
\textup{(i) Fusion rules.} The integral subcategory $\K$
contains $R$ and $\FP(\K)=|R|=\alpha$. The algebra $A$ determines
a connected separable algebra $Q$ in $\K$ with $|Q|=m$ and
$\K=\cat{Q}$. One has
\[
 \Irr(\D)=\Irr(\K)\sqcup X\Irr(\K),\qquad
 X^2\simeq\one\oplus XQ,\qquad XY\simeq\sigma(Y)X\quad(Y\in\K),
\]
with no repetitions in the two families of simples. Here $\sigma$
is a tensor autoequivalence of $\K$ whose square fixes every simple class.

\smallskip\noindent
\textup{(ii) Hopf algebra and coaction.} The simple $s$
induces a fiber functor $T\colon\K\to\vct$. There is a cosemisimple
Hopf algebra $L$ of dimension $\alpha$ with $\K\simeq\operatorname{Comod}(L)$
and forgetful functor $T$. As right $L$-comodule algebras, $T(R)\simeq L$.
As a complex algebra, $T(Q)$ has block sizes $d_j$, and
\[
 T(Q)\simeq\prod_{j=1}^k M_{d_j}(\CC),\qquad \#\Maps(Q,R)=n .
\]
The coaction on $T(Q)$ has scalar coinvariants and its coefficients
generate $L$. The algebra $T(Q)$ is commutative exactly when $n=m$.
\end{major}

The internal end $R$ of $s$ determines $T$ and hence the symmetry
$L$. The algebra $Q$ records the nonunit part of $X^2$ and determines
the coaction $T(Q)\to T(Q)\otimes L$ (Table~\ref{tab:ends}).
When every block is scalar, this coaction permutes $m$ points.

\begin{major}[Quantum permutation reconstruction]\label{main:D}
Suppose $\D=\cat{X}$, $\alpha\in\ZZ$ and $n=m$. Then
$T(Q)\simeq\CC^m$, and the coaction of Theorem~\ref{main:C}
is the transitive quantum permutation action associated to a
Hopf quotient
\[
 A_s(m,\CC)\twoheadrightarrow L,\qquad \dim L=\alpha .
\]
For $m\le4$ it suffices to assume $n\ge1$ in place of $n=m$.
\end{major}

Here $A_s(m,\CC)$ is the universal quantum permutation algebra
\cite{Bic,BBN}. Transitivity means that the coinvariants are the
scalars. The last assertion follows from Corollary~\ref{cor:deficit}.

\subsection{Recognition at the minimum}
We say that $(\D,X)$ has the \emph{Haagerup--Izumi fusion rules}
if its distinct simples are $g,gX$ for $g$ in an abelian group
$\Gamma$ of $m$ invertibles and
\[
 Xg\simeq g^{-1}X,\qquad X^2\simeq\one\oplus\bigoplus_{g\in\Gamma}gX .
\]

\begin{major}[Recognition at minimum dimension]\label{main:E}
\leavevmode\par\noindent\textup{(i)} If $n\ge1$ and $\alpha=m$, then $\D=\cat{X}$ and
$Q\simeq R$ as algebras. Thus $T(Q)$ is the regular $L$-comodule algebra.

\smallskip\noindent
\textup{(ii)} If $n=m$ and $\alpha=m$, the coaction of
Theorem~\ref{main:D} is the regular action of a group $G$ of order $m$.
With $\CC^G$ the function algebra on $G$, one has
\[
 L\simeq\CC^G,\qquad (\K,R)\simeq(\Rep(G),\CC^G).
\]

\smallskip\noindent
\textup{(iii)} If $n=m$ and $m$ is odd, then $\alpha=m$ if and
only if $(\D,X)$ has the Haagerup--Izumi fusion rules.
\end{major}

For $\D=\cat{X}$ and $n=m$ in any order, Corollary~\ref{cor:square}
characterizes these rules by $\ell(X^2)=m+1$ and self-duality of
every noninvertible simple, where $\ell$ counts summands with
multiplicity. The pointed subcategory then has trivial associator class.

\Needspace{8\baselineskip}
\subsection{Relation to earlier work}
Here \emph{quadratic} refers to the relation for $N_X$.
A near-group category has one noninvertible simple \cite{Th}.
In Izumi's quadratic categories the noninvertible simples form
one orbit under left and right multiplication by invertibles
\cite[Section 2.1]{Iz}. In our setting the rank is that of $\M$,
and the $4442$ example has noninvertible simples of different dimensions.

Rank-two module categories enter the Morita classification of the
Fibonacci Hecke category of type $A_3$ by He, Liu and Palcoux
\cite[Proposition 2.1, Corollary 2.2 and proof of Theorem 7.1]{HLP}. They compute a Gram matrix from
the coordinates of module functors. We use the coordinates of
ambient objects to recover fusion rules. For a Coxeter generator
$X$ in their category the action matrix is Fibonacci, so $m=1$,
$t=(1+\sqrt5)/2$, and the internal end
$A=X\otimes X^*\simeq\one\oplus X$ acts on $r=Xs$ by evaluation.
The simples indexed by $w\in S_4$ have dimensions $t^{\ell(w)}$,
where $\ell(w)$ is Coxeter length. The length polynomial gives
\[
 \alpha=\frac{\sum_{w\in S_4}t^{2\ell(w)}}{1+t^2}
       =(1+t^2+t^4)(1+t^2+t^4+t^6)=84+132t .
\]
Thus $(e,c)=(84,132)$ by Theorem~\ref{main:A}, the first row
of their Gram matrix. In particular $c$ can be positive when
$X$ generates only a proper subcategory.

The sphericalization argument of Thornton \cite[Section 2]{Th}
for near-group categories compares a signed fusion multiplicity
with the original one. In Theorem~\ref{main:B} we compare sums weighted
by the dimensions of simples in $\K$. Izumi's inversion theorem
\cite[Theorem 2.2]{Iz} starts with a spherical quadratic category
in the sense of his Definition~2.1, with odd group order and odd
multiplicity. In Theorem~\ref{main:E} we first recover a representation
category. We then use formal codegrees \cite{Os} and twisted
automorphisms \cite{Dav} to prove pointedness and inversion together.

Bichon's universality theorem \cite[Theorem 3.9]{Bic} describes
cosemisimple Hopf coactions on $\CC^m$ in characteristic zero.
Here the module data also determine the algebra carrying the
coaction, even when some blocks have size greater than one.

Sections~\ref{sec:two}--\ref{sec:dimension} prove Theorem~\ref{main:A}.
Section~\ref{sec:reconstruction} proves sphericality and reconstruction
(Theorems~\ref{main:B}--\ref{main:D}). Section~\ref{sec:minimum} proves
Theorem~\ref{main:E}, and Section~\ref{sec:targets} treats extremal
algebra maps and the $4442$ example.

\section{Rank-two actions and quadratic coordinates}\label{sec:two}

We use the data of \eqref{eq:actionX} and a connected separable
algebra $A=\one\oplus X$. We do not yet assume that $X$ generates
$\D$. We use juxtaposition for tensor products and module actions,
suppressing associativity and unit constraints. A coefficient
denotes a direct sum of copies, as in $mr=r^{\oplus m}$.
Connectedness means $\dim\Hom(\one,A)=1$, and separability means
that multiplication admits a bimodule section.

The relation $Xs\simeq r$ forces $X$ to be simple. Indeed, tensoring
any nonzero object with $s$ is nonzero by rigidity. The regular
pairing on $A$, obtained by projecting the product onto the unit,
induces a nonzero map from the simple right regular module to the
dual of the left regular module. It is an isomorphism by equality
of dimensions. Thus $X^*\simeq X$.

\subsection{Left actions and restriction}
Let $F$ be the matrix of the forgetful functor
$ {}_A\M\to\M$ on simple objects, with rows indexed by $s,r$.
Here $ {}_A\M$ is the category of left $A$-modules in $\M$.
It is semisimple by separability. In fact any splitting after
forgetting the action can be averaged with a separability element
to obtain a module splitting.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:columns}
Up to permutation the columns of $F$ are
\begin{equation}\label{eq:columns}
 \binom{1}{1},\quad \binom{0}{d_1},\ \ldots,\ \binom{0}{d_k},
 \qquad d_j\in\ZZ_{>0},\qquad \sum_{j=1}^k d_j^2=m .
\end{equation}
The number of left $A$-actions on $r$ is $\#\{j:d_j=1\}$.
It equals $m$ exactly when every $d_j=1$.
\end{lemma}
\begin{proof}
Free adjunction gives $FF\tr=I+N_X$. The first row has squared
norm one and inner product one with the second row. This determines
the first column and leaves squared norm $m$ in the second row.
A module with underlying object $r$ is simple. Any two choices of
identification with $r$ differ by a nonzero scalar and hence give
the same action. Thus each column $\binom01$ gives exactly one
action.
\end{proof}

\begin{cor}[The action deficit]\label{cor:deficit}
For the number $n$ of left $A$-actions on $r$ one has
\[
 m-n=\sum_{d_j\ge2}d_j^2\in4\ZZ_{\ge0}+9\ZZ_{\ge0}.
\]
In particular, if $1\le m\le4$ and $n\ge1$, then $n=m$.
\end{cor}
\begin{proof}
Remove the terms $d_j^2=1$ from \eqref{eq:columns}. Each even
square is a multiple of four, and each odd square at least nine
is nine plus a nonnegative multiple of four. A positive deficit
is therefore at least four, whereas $n\ge1$ gives $m-n\le m-1$.
\end{proof}

The same restriction occurs for the deficit in the algebra map
count at linear equality \cite[Corollary 3.2]{EH}. Here we compare
the count on $r$ with the multiplicity of $r$ in $Xr$.

\subsection{Dimensions of internal Homs}\label{sub:ends}
The results of this subsection depend only on the module action
\eqref{eq:actionX} and do not require an algebra structure on
$\one\oplus X$.

For $p,q\in\M$ the object $\iHom_{\M}(p,q)$ represents the functor
$Y\mapsto\Hom_{\M}(Yp,q)$ on $\D$. Composition gives the algebra
$\iEnd_{\M}(p)=\iHom_{\M}(p,p)$. For a simple $p$ it is connected
separable. Indeed, module reconstruction identifies the component
generated by $p$ with right modules over this algebra, taking $p$
to the regular module \cite[Theorem 1]{O}. Over $\CC$,
semisimplicity of that module category implies separability
\cite[Theorem 2.5.4 and Corollary 2.6.9]{DSPS}.
In particular $\M\simeq\D_R$ carries $s$ to $R$ and $r$ to $X\otimes R$.

For $Y\in\D$ let $N_Y$ denote its action matrix in the ordered
basis $(s,r)$, as in \eqref{eq:actionX}. Underlying dimensions in
$\D_R$ give positive weights on $s,r$ which scale by $|Y|$ under
the action of $Y$. Normalizing the
weight at $s$ to one gives $t$ at $r$, and \eqref{eq:actionX}
yields $t^2=1+mt$. This proves the formula for $t$ in the introduction.

\begin{lemma}[Quadratic dimension coordinates]\label{lem:coords}
For $Y\in\D$ put $a_Y=[Ys:s]$ and $b_Y=[Ys:r]$. These are the
unique nonnegative integer coordinates satisfying
\begin{equation}\label{eq:two-coeff}
 |Y|=a_Y+b_Yt,\qquad
 N_Y=a_Y I+b_Y N_X
     =\begin{pmatrix}a_Y&b_Y\\ b_Y&a_Y+mb_Y\end{pmatrix}.
\end{equation}
For simple $Y$ they are also the multiplicities in the internal Homs,
\[
 a_Y=[Ys:s]=[R:Y],\qquad b_Y=[Ys:r]=[Yr:s]=[H:Y].
\]
\end{lemma}
\begin{proof}
Taking weights in $Ys\simeq a_Ys\oplus b_Yr$ gives $|Y|=a_Y+b_Yt$.
Since $m>0$, the number $t$ is irrational, so the coordinates are
unique. The weight of $Yr$ is $t|Y|=b_Y+(a_Y+mb_Y)t$, which
determines the second column. For simple $Y$, the representing
property identifies $[Ys:s]$ with $[R:Y]$ and $[Yr:s]$ with $[H:Y]$.
\end{proof}

By \eqref{eq:two-coeff}, $\K$ consists of the objects with $b_Y=0$.
It is closed under summands by nonnegativity, under products by
multiplicativity of dimension, and under duals by rigidity.
The entries of the regular element acting on $\M$ are dimensions
of internal Homs. More precisely,
\begin{equation}\label{eq:regular}
 \sum_{Y\in\Irr(\D)} |Y|N_Y
   =\alpha\begin{pmatrix}1&t\\ t&t^2\end{pmatrix}.
\end{equation}
Indeed, the matrix on the left is symmetric, and multiplication
on the left by $N_X$ scales it by $t$ by the regular element
identity. Its image is the line spanned by $(1,t)\tr$, on which
it acts by $\sum_Y |Y|^2=\FP(\D)$. This gives \eqref{eq:regular}.
Reading off the dimensions of the internal Homs gives
\begin{equation}\label{eq:ends}
 |R|=\alpha,\qquad |H|=t\alpha,\qquad |\iEnd_{\M}(r)|=\alpha t^2 .
\end{equation}

\subsection{Multiplicities from a left action}\label{sub:multiplicities}
Fix a left $A$-module $P$ with underlying object $r$.
Let $U\colon\D_A\to\D$ forget the right $A$-action. For $W\in\D_A$
we use $a_W,b_W$ for the coordinates of $UW$.

Recall that $UH_P=H=\iHom_{\M}(r,s)$. The right action on $H_P$
corresponds under adjunction to the action on $P$ followed by evaluation,
\[
 H\otimes A\otimes r\longrightarrow H\otimes r\longrightarrow s .
\]
The module axioms follow from those of $P$. Under the same adjunction,
right $A$-linearity is precisely the balancing condition, so
\begin{equation}\label{eq:represented}
 \Hom_{\D_A}(W,H_P)\simeq\Hom_{\M}(W\otimes_A P,s).
\end{equation}

\begin{lemma}[Module integrality principle]\label{lem:module-residue}
For a simple right $A$-module $W$ one has
\begin{equation}\label{eq:residue}
 \boxed{[H_P:W]=[W\otimes_A P:s]=\frac{b_W-a_W}{m}.}
\end{equation}
Write $u_W$ for this common value. For arbitrary $W$, extend $u_W$
by additivity, so that $u_W=\dim\Hom_{\D_A}(W,H_P)$.
\end{lemma}
\begin{proof}
The first equality follows from \eqref{eq:represented} and simplicity.
The weight of $W\otimes_A P$ in $\M$ is $|UW|t/(1+t)$.
Indeed both weight after applying the module functor $-\otimes_A P$
and underlying dimension are nonzero nonnegative dimension vectors
on $\D_A$. This module category is indecomposable since the
simple regular module generates it. The action matrix of the
regular element on $\D_A$ is strictly positive, since any two
simples are connected by tensoring with an object of $\D$.
Perron--Frobenius therefore makes the two vectors proportional.
At $W=A$ the weights are $t$ and $1+t$.
Now
\[
 (a_W+b_Wt)\frac{t}{1+t}
 =\frac{b_W-a_W}{m}+\frac{a_W+(m-1)b_W}{m}\,t .
\]
Uniqueness of the two coordinates proves \eqref{eq:residue}.
\end{proof}

\begin{cor}[The complement of the regular module]\label{cor:complement}
There is a simple right $A$-module $\Zr$ satisfying
\[
 X\otimes A\simeq A\oplus \Zr,\qquad U\Zr\simeq X^2-\one,\qquad
 (a_{\Zr},u_{\Zr})=(0,1).
\]
Here $X^2-\one$ denotes the complement of the unit. In particular
$[X^2:X]=1$. For each nonunit simple constituent $Y$ of $X^2$,
\[
 a_Y=0,\qquad 1\le [X^2:Y]\le b_Y .
\]
If $b_Y=1$, then $Y\simeq gX$ for an invertible $g$.
\end{cor}
\begin{proof}
Free adjunction gives one copy of $A$ in $X\otimes A$.
Since $X$ is self-dual, the remaining summand has carrier
$X^2-\one$, with coordinates $(0,m)$. Every nonzero summand with
first coordinate zero has second coordinate a positive multiple
of $m$ by Lemma~\ref{lem:module-residue}. The complement is thus
simple, and $\dim\End_A(X\otimes A)=2=1+[X^2:X]$.
For $Y$ as in the statement, $Y\otimes A$ contains $[X^2:Y]$
copies of $\Zr$ by adjunction. Apply \eqref{eq:residue}, using
$u_{Y\otimes A}=[Yr:s]=b_Y$ and $u_{\Zr}=1$.

If $b_Y=1$, remove the single copy of $\Zr$ from $Y\otimes A$.
The remainder has coordinates $(1,1)$. By free adjunction each
simple summand has a carrier containing $Y$, so there is only
one such summand, with carrier $Y\oplus g$ for an invertible $g$.
The inclusion of $g$ gives a nonzero map from the simple module
$g\otimes A$ to this summand, hence an isomorphism. Thus $Y\simeq gX$.
\end{proof}

\section{The global dimension identity and gaps}\label{sec:dimension}

\subsection{The internal Hom and the first gap}
By Lemma~\ref{lem:module-residue} and Corollary~\ref{cor:complement},
$H_P$ contains the right complement $\Zr$ exactly once. The other
multiplicities determine the gap above the minimum.

\begin{prop}[Global dimension identity]\label{prop:identity}
Under the rank-two hypotheses above,
\begin{equation}\label{eq:alpha}
 \boxed{\displaystyle
 \frac{\FP(\D)}{1+t^2}
 =m\,\dim\End_{\D_A}(H_P)
  +(1+t^{-1})\dim\Hom_{\D}(R,H).}
\end{equation}
Equivalently, in terms of multiplicities,
\[
 \alpha=m\sum_{W\in\Irr(\D_A)}u_W^2
       +(1+t^{-1})\sum_{Y\in\Irr(\D)}a_Y b_Y .
\]
\end{prop}
\begin{proof}
Since $r\simeq Xs$, rigidity identifies $H$ with $R\otimes X^*$.
Thus $|H|=t\alpha$, and $[H:Y]=b_Y$ by Lemma~\ref{lem:coords}.
On the other hand, \eqref{eq:residue} gives $|UW|=(1+t)a_W+mtu_W$.
Summing over the simple right modules with multiplicities
$u_W=[H_P:W]$ from \eqref{eq:residue} gives
\[
 t\alpha=\sum_W u_W |UW|
         =(1+t)\sum_W u_W a_W+mt\sum_W u_W^2 .
\]
The last sum of squares is $\dim\End_{\D_A}(H_P)$. By additivity,
$\sum_W u_W a_W=a_H=\sum_Y a_Y b_Y=\dim\Hom_{\D}(R,H)$.
Divide by $t$.
\end{proof}

\begin{prop}[Global dimension rigidity]\label{prop:dimensiongap}
One has
\[
 \alpha=m\quad\Longleftrightarrow\quad
 H_P\text{ is simple}\quad\Longleftrightarrow\quad H_P\simeq \Zr .
\]
If $H_P$ is reducible then $\alpha\ge2m$. At the minimum every simple $Y$ of
$\D$ satisfies $a_Y b_Y=0$.
\end{prop}
\begin{proof}
Since $\Zr$ occurs once, simplicity is equivalent to $H_P\simeq \Zr$.
In that case the second term in \eqref{eq:alpha} vanishes since $a_{\Zr}=0$.
If $H_P$ is reducible its endomorphism algebra has dimension at
least two. Finally, at equality the sum of the nonnegative integers
$a_Y b_Y$ vanishes.
\end{proof}

\subsection{The second gap}
\begin{proof}[Proof of Theorem~\ref{main:A}]
For any choice of $P$, Proposition~\ref{prop:identity} gives
\eqref{eq:mainidentity}. Since $1+t^{-1}$ is irrational, the
integers $e,c$ are independent of $P$. Proposition~\ref{prop:dimensiongap}
gives the simplicity criterion and excludes $(m,2m)$.

Now suppose $\D=\cat{X}$. To exclude $(2m,3m)$ we show that $e=2$ forces $c=0$.

For $m=1$, Corollary~\ref{cor:complement} gives $X^2=\one\oplus X$,
so $\alpha=1$. For $m=2$ the same corollary gives
$X^2=\one\oplus X\oplus gX$ for an invertible $g\ne\one$,
since the remaining constituent has coordinates $(0,1)$.
Free adjunction gives $[gX\otimes A:\Zr]=[X^2:gX]=1$.
As $gX\otimes A=gA\oplus g\Zr$ and $a_{gA}=1\ne a_{\Zr}$, we have
$g\Zr\simeq \Zr$. On its carrier $X\oplus gX$, tensoring by $g$
therefore interchanges the two summands. As $\one$ is
the only invertible in $X^2$, $g^2X\simeq X$ forces $g^2=\one$.
Duality gives $Xg\simeq gX$, so $\one,g,X,gX$ exhaust the simples
of $\cat{X}$ and $\alpha=2$.

Suppose $m\ge3$ and $e=2$. By Proposition~\ref{prop:identity},
$c=\sum_Y a_Y b_Y$, with sums over simples of $\D$. Computing
$|R|$ from $[R:Y]=a_Y$ and using $t^{-1}=t-m$ gives
\[
 \sum_Y a_Y^2+ct=\alpha=2m+(1+t-m)c,\qquad
 \sum_Y a_Y^2=2m-(m-1)c .
\]
If $c=1$, a unique simple $V$ has both coordinates positive,
and they are $(1,1)$. It follows that $\FP(\K)=m$. For
$Y\in\Irr(\K)$, the product $YV$ has no integral constituent
by rigidity. Its first coordinate $|Y|$ therefore forces $|Y|$
copies of $V$, exhausting its dimension. Thus $VV^*$ contains
each such $Y$ with multiplicity $|Y|$. This gives
$m=\FP(\K)\le a_{VV^*}=2$, a contradiction.

If $c\ge2$, the sum of squares is at most two. The unit and at
least one other simple have positive first coordinate. Hence
the only such simples are $\one$ and a simple $V$ with coordinates
$(1,c)$. As $e=2$ and $H_P$ contains $\Zr$ once, we have
$H_P=\Zr\oplus W$ with $W$ simple. Now $a_{\Zr}=0$ and
$[H:V]=b_V=c$, so $[UW:V]=c$ and $a_W=a_H=c$.
Free adjunction gives $c$ copies of $W$ in $V\otimes A$. Taking
first coordinates yields $1+c\ge c^2$, again impossible.

Thus $e=2$ forces $c=0$, while $e\ge3$ gives $\alpha\ge3m$.
Figure~\ref{fig:gaps} summarizes the two gaps.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=2.45cm,y=1cm,font=\small]
\draw[gray!75!black] (-.25,0)--(3.6,0) node[right,black] {$\alpha/m$};
\draw[very thick,red!65!black] (.035,0)--(.965,0) (1.035,0)--(1.965,0);
\draw[very thick,teal!72!black,->] (2,0)--(3.6,0);
\fill (0,0) circle (2.4pt);
\fill (2,0) circle (2.4pt);
\draw[fill=white,thick] (1,0) circle (2.6pt);
\foreach \x/\n in {0/1,1/2,2/3}{\node[below=3pt] at (\x,0) {$\n$};}
\node[above=3pt] at (0,0) {Minimum};
\node[above=3pt] at (1,0) {Open};
\node[above=3pt] at (2,0) {$4442$};
\end{tikzpicture}
\caption{Theorem~\ref{main:A} excludes $(1,2)$ and $(2,3)$ for $\alpha/m$.
The value $3$ occurs for $m=4$ (Proposition~\ref{prop:4442}).
Attainment along the ray is not asserted.}
\label{fig:gaps}
\end{figure}

\Needspace{10\baselineskip}
\section{The integral sector and reconstruction}\label{sec:reconstruction}

Throughout this section $\alpha\in\ZZ$. For Theorem~\ref{main:B}
we assume only \eqref{eq:actionX} and $X\simeq X^*$ in addition
to integrality. Both \eqref{eq:two-coeff} and \eqref{eq:ends} follow
from the module action alone.

\subsection{The two families of simple objects}
By Lemma~\ref{lem:coords} and \eqref{eq:ends},
\[
 \alpha=|R|=\sum_{Y\in\Irr(\D)}a_Y^2
             +t\sum_{Y\in\Irr(\D)}a_Yb_Y .
\]
Irrationality of $t$ and nonnegativity give $a_Yb_Y=0$ for every
simple $Y$. Since $[R:Y]=a_Y$, we obtain
\[
 R\simeq\bigoplus_{Y\in\Irr(\K)}|Y|Y,\qquad \FP(\K)=|R|=\alpha .
\]
For $Y,Y'\in\K$, rigidity gives
\[
 \Hom(XY,XY')\simeq\Hom(Y,X^2Y')\simeq\Hom(Y,Y').
\]
Indeed $X^2-\one$ has first coordinate zero and tensoring by an
integral object preserves that property. Thus the $XY$ for simple
$Y$ are distinct simples outside $\K$. Their squared dimensions
sum to $t^2\alpha$, accounting for the entire complement. The
same argument applies to $YX$.

The equivalences $Y\mapsto XY$ and $Y\mapsto YX$ from $\K$ to the
additive complement define $\sigma$ with natural isomorphisms
$XY\simeq\sigma(Y)X$. Moving $X$ successively past $Y$ and $Y'$
gives the tensor constraint by full faithfulness of $-\otimes X$.
Coherence follows by moving past three factors and using the
associator. Comparing the integral summands of $X^2Y$ and
$\sigma^2(Y)X^2$ gives $\sigma^2(Y)\simeq Y$.

In particular, writing $q_Y=[X^2:XY]$, we have
\begin{equation}\label{eq:twofamilies}
 X^2\simeq\one\oplus\bigoplus_{Y\in\Irr(\K)}q_Y\,XY,\qquad
 \sum_Y q_Y|Y|=m .
\end{equation}
Indeed $X^2-\one$ has coordinates $(0,m)$.

\Needspace{12\baselineskip}
\subsection{Automatic sphericality}
The proof uses the weighted sum $\sum_Y q_Y|Y|=m$.
The individual multiplicities $q_Y$ may differ from $|Y|$,
as in the $4442$ example.

\begin{proof}[Proof of Theorem~\ref{main:B}]
Consider the sphericalization $\pi\colon\widetilde{\D}\to\D$
of \cite[Remark 3.1 and Proposition 5.14]{ENO}. Each simple has
two lifts of opposite nonzero dimensions, interchanged by tensoring
with the negative lift of the unit \cite[Section 5.1]{Os}.
The dimension of either lift squares to the squared norm of the
simple downstairs \cite[Corollary 2.10 and Remark 3.1]{ENO}.
Squared norms also agree in $\K$ and $\D$, since the two traces
defining them use the same duality maps in a full fusion subcategory.

As $\FP(\K)=\alpha$ is integral, $\K$ has a positive spherical
structure \cite[Propositions 8.23 and 8.24]{ENO}. For each simple
$Y\in\K$ choose the unique lift $\widetilde Y$ of dimension $|Y|$.
These lifts are closed under duals and their products decompose into
chosen lifts. Indeed, the sum of the absolute dimensions of the
summands of $\widetilde Y\widetilde Y'$ is already $|Y|\,|Y'|$,
so no negative lift occurs.

Choose a lift $\widetilde X$ of dimension $x$. It is self-dual,
since its dual lifts $X$ with the same dimension. For each $Y$
the product $\widetilde X\widetilde Y$ is a simple lift of $XY$
of dimension $x|Y|$. In $\widetilde X^2$ let $q_Y^+$ and $q_Y^-$
count this lift and the opposite one, respectively. The tensor
unit occurs once by self-duality. Thus \eqref{eq:twofamilies} gives
\[
 q_Y^++q_Y^-=q_Y,\qquad
 x^2=1+\tilde m x,\qquad \tilde m=\sum_Y(q_Y^+-q_Y^-)|Y|,\qquad |\tilde m|\le m .
\]
Changing the lift of $X$ leaves its square unchanged and interchanges
the signs for every $Y$. We may therefore take $\tilde m\ge0$.

Summing squared norms over the two families gives
$\dim(\D)=\sum_Y(1+x^2)|Y|^2=\alpha(1+x^2)$. By
\cite[Proposition 8.22]{ENO} the quotient
\[
 \frac{\dim(\D)}{\FP(\D)}=\frac{1+x^2}{1+t^2}
\]
is an algebraic integer. For $E=\mathbb Q(x,t)$ its absolute norm is
\[
 \left|N_{E/\mathbb Q}\left(\frac{1+x^2}{1+t^2}\right)\right|
 =\left(\frac{\tilde m^2+4}{m^2+4}\right)^{[E:\mathbb Q]/2}.
\]
Indeed, for a positive integer $j$ the roots of $z^2=1+jz$ are
conjugate, since $j^2+4$ is nonsquare. The two values of $1+z^2$
have product $j^2+4$. For $\tilde m=0$ we have $1+x^2=2$, giving the
same formula. A nonzero algebraic integer has absolute norm at least one,
so $\tilde m=m$. Hence $\sum_Y q_Y^-|Y|=0$ and every $q_Y^-$ vanishes.
The argument allows either sign of $x$.

It remains to check closure of the chosen lifts. The mixed products
$\widetilde X\widetilde Y$ and $\widetilde{\sigma(Y)}\widetilde X$
are simple lifts of the same object and have equal dimension, since
$\sigma$ preserves Frobenius--Perron dimensions. They are therefore
isomorphic. Moving factors past $\widetilde X$ in either direction
reduces all products to those in $\K$ and the square just treated.
The same rule identifies $(\widetilde X\widetilde Y)^*$ with
$\widetilde X\widetilde{\sigma^{-1}(Y^*)}$. Thus the full additive
subcategory on the chosen lifts is a fusion subcategory.
The restriction of $\pi$ to it is a tensor equivalence, since it
induces a bijection on simples and is fully faithful on them.
This equivalence transports the spherical structure to $\D$.
\end{proof}

\Needspace{16\baselineskip}
\subsection{The generating algebra and its Wedderburn blocks}
Assume $n\ge1$ and $\D=\cat{X}$. Alongside the right module $\Zr$
of Corollary~\ref{cor:complement}, we use its left-module counterpart
$\Zl$, defined by the second decomposition below.
\[
 X\otimes A\simeq A\oplus \Zr\quad\text{in }\D_A,\qquad
 A\otimes X\simeq A\oplus \Zl\quad\text{in } {}_A\D .
\]
The internal end $R$ of $s$ gives the fiber functor $T$ and hence
the Hopf algebra $L$. The internal end $Q$ of $\Zl$ determines the
coaction on $T(Q)$ and the nonunit part of $X^2$.

\begin{table}[!ht]
\caption{The internal ends for the left $\D$-action on $\M$
and the right $\K$-action on $ {}_A\D$, respectively.}\label{tab:ends}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
 & $R$ & $Q$ \\
\midrule
Source & Simple object $s$ in $\M$ & Complement $\Zl$ in $ {}_A\D$ \\
Evaluation & $Rs\to s$ & $\Zl Q\to \Zl$ \\
$\FP$ & $\alpha$ & $m$ \\
Role & Determines the fiber functor $T$ & Gives $X^2\simeq\one\oplus XQ$ \\
Hopf interpretation & Regular comodule algebra $L$ & Distinguished comodule algebra $T(Q)$ \\
\bottomrule
\end{tabular*}
\end{table}

At $\alpha=m$, one left $A$-action on $r$ suffices for
$Q\simeq R$ as algebras (Section~\ref{sub:regular}).

\begin{proof}[Proof of Theorem~\ref{main:C}]
The complement $\Zl$ is simple, since the free module $A\otimes X$
contains $A$ once and has
endomorphism space of dimension $1+[X^2:X]=2$ by
Corollary~\ref{cor:complement}. Its carrier is $X^2-\one$.
Let $Q$ be the internal end of $\Zl$ for the right
$\K$-action on $ {}_A\D$. For $Y\in\K$ we have
\[
 \Hom_{\K}(Y,Q)\simeq\Hom_A(\Zl\otimes Y,\Zl)
 \simeq\Hom_{\D}(XY,X^2-\one).
\]
The last identification is free adjunction, since
$\Hom_A(A\otimes Y,\Zl)=0$. To see that $Q$ is connected and
separable, apply the internal end construction of
Section~\ref{sub:ends} to the left $\K^{\mathrm{rev}}$-module
category generated by $\Zl$. In $\K$ the product $\mu_Q$ is
determined by evaluation $\mathrm{ev}\colon \Zl Q\to \Zl$ via
$\mathrm{ev}(\mathrm{ev}\otimes\id_Q)=\mathrm{ev}(\id_{\Zl}\otimes\mu_Q)$.

It follows from \eqref{eq:twofamilies} that $[Q:Y]=q_Y$ for
simple $Y\in\K$. Thus $|Q|=m$ and the product rules are
\begin{equation}\label{eq:quadraticK}
 X^2\simeq\one\oplus XQ,\qquad XY\simeq\sigma(Y)X\quad(Y\in\K).
\end{equation}
The additive closure
of $\cat{Q}$ and $X\cat{Q}$ is stable under left multiplication
by $X$, since $X^2Y\simeq Y\oplus XQY$ for $Y\in\cat{Q}$.
It contains all powers of the self-dual generator $X$.
Its integral part is therefore $\K=\cat{Q}$.

\smallskip\noindent
\emph{The fiber functor.}
For $Y\in\K$ we have $Ys\simeq |Y|s$. Thus the additive category
generated by $s$ is a rank-one $\K$-module category. In the model
$\M\simeq\D_R$, set
\begin{equation}\label{eq:fiber}
 T(Y)=\Hom_R(R,Y\otimes R),\qquad
 T(Y)\otimes T(Y')\longrightarrow T(YY'),\quad
 u\otimes v\longmapsto(\id_Y\otimes v)u .
\end{equation}
The composites of summand inclusions for $YR$ and $Y'R$ form
a basis for $T(YY')$, so the tensor constraint is invertible.
The module constraints give coherence. Semisimplicity and
$\dim T(Y)=|Y|$ give exactness and faithfulness.

Composition pairs $\Hom_R(YR,R)\simeq\Hom_{\K}(Y,R)$ perfectly
with $T(Y)$, since $YR$ is a sum of copies of the simple module $R$.
For $a\colon Y\to R$ write $\bar a=\mu_R(a\otimes\id_R)$.
For $b\colon Y'\to R$ and $u,v$ as in \eqref{eq:fiber},
associativity gives
\[
 \overline{\mu_R(a\otimes b)}\,(\id_Y\otimes v)u
       =(\bar a u)(\bar b v)\in\End_R(R)=\CC .
\]
The unit pairs to one. Thus $R$ is the algebra obtained by applying
the right adjoint of $T$ to $\CC$. Algebra maps $Q\to R$ in $\K$
therefore correspond to characters of $T(Q)$,
\begin{equation}\label{eq:characters}
 \Maps(Q,R)\simeq\Maps(T(Q),\CC).
\end{equation}

\smallskip\noindent
\emph{The Wedderburn blocks.}
We claim that
\begin{equation}\label{eq:blocks}
 T(Q)\simeq\End_{A\text{-}R}(\Zl\otimes R)^{\mathrm{op}}
      \simeq\prod_{j=1}^k M_{d_j}(\CC)
\end{equation}
as algebras.
Under $\M\simeq\D_R$, the left $A$-modules in $\M$ are
$(A,R)$-bimodules. Let $P_0,P_1,\ldots,P_k$ correspond to the
columns of \eqref{eq:columns} in that order. The choices of $P$
in Section~\ref{sub:multiplicities} are precisely the $P_j$ with
$d_j=1$. Free adjunction gives
\[
 A\otimes s\simeq P_0,\qquad
 A\otimes r\simeq P_0\oplus\bigoplus_{j=1}^k d_jP_j .
\]
Since $r\simeq Xs$ and $A\otimes X\simeq A\oplus \Zl$ as left
modules, cancellation gives $\Zl\otimes R\simeq\bigoplus_j d_jP_j$.
The $P_j$ are pairwise nonisomorphic simples. Taking the transpose
on each matrix block identifies its opposite with the same matrix
algebra, giving the second isomorphism.

There is an algebra anti-isomorphism
\[
 T(Q)\longrightarrow\End_{A\text{-}R}(\Zl\otimes R),\qquad
 u\longmapsto\Phi(u)=(\mathrm{ev}\otimes\id_R)(\id_{\Zl}\otimes u).
\]
Indeed, precomposing with the free-module units identifies this
map with the composite
\[
 \Hom_{\K}(\one,QR)\simeq\Hom_{\K}(R^\vee,Q)
 \simeq\Hom_A(\Zl R^\vee,\Zl)\simeq\Hom_A(\Zl,\Zl R),
\]
where evaluation is $R\otimes R^\vee\to\one$ and coevaluation is
$\one\to R^\vee\otimes R$. The tensor constraint in \eqref{eq:fiber}
gives $uv=(\mu_Q\otimes\id_R)(\id_Q\otimes v)u$. Hence
\[
 \Phi(v)\Phi(u)
 =(\mathrm{ev}\otimes\id_R)(\mathrm{ev}\otimes\id_{QR})
  (\id_{\Zl Q}\otimes v)(\id_{\Zl}\otimes u)=\Phi(uv)
\]
by the evaluation identity. The unit acts as the identity.
This proves \eqref{eq:blocks}. Each scalar block gives one
character, and the larger blocks give none. By \eqref{eq:characters}
and Lemma~\ref{lem:columns}, there are $n$ algebra maps $Q\to R$.
The algebra $T(Q)$ is commutative precisely when all $d_j=1$,
or equivalently $n=m$.

\smallskip\noindent
\emph{The coaction.}
Reconstruct $\K$ as the category of finite-dimensional right
comodules of $L=\End(T)^*$ \cite[Theorem 5.3.12]{EGNO}.
Then $L$ is cosemisimple and $\dim L=\FP(\K)=\alpha$. The right
adjoint of $T$ sends a vector space $V$ to $V\otimes L$, with lax
tensor structure induced by multiplication in $L$. Its value at
$\CC$ is $R$, so $T(R)$ is the regular $L$-comodule algebra.

The coinvariants of $T(Q)$ are $\Hom_{\K}(\one,Q)=\CC$.
The regular pairing makes $Q$ self-dual as an object. Since $Q$
generates $\K$, every simple occurs in a tensor power of $Q$.
The coefficients of each such summand are linear combinations of
products of coefficients of $T(Q)$. As the simple coefficient
spaces span $L$, the coefficients of $T(Q)$ generate $L$.
\end{proof}

\subsection{The commutative case}
\begin{proof}[Proof of Theorem~\ref{main:D}]
For $n=m$ all blocks in \eqref{eq:blocks} are scalar, so
$T(Q)\simeq\CC^m$. Since $L$ is cosemisimple over $\CC$, the
coaction induces a Hopf map $A_s(m,\CC)\to L$ by
\cite[Theorem 3.8(3)]{Bic}. Its image contains the coaction
coefficients, hence is all of $L$ by Theorem~\ref{main:C}.
Scalar coinvariants give transitivity. For $m\le4$,
Corollary~\ref{cor:deficit} gives $n=m$ as soon as $n\ge1$.
\end{proof}

\Needspace{10\baselineskip}
\section{Recognition at the minimum}\label{sec:minimum}

\subsection{The regular action}\label{sub:regular}
First assume only $n\ge1$ and $\alpha=m$. Restricting the module
action to $\cat{X}$ preserves both \eqref{eq:actionX} and the left
$A$-actions. Theorem~\ref{main:A} applied to $\cat{X}$ gives
\[
 m(1+t^2)\le\FP(\cat{X})\le\FP(\D)=m(1+t^2).
\]
Consequently $\D=\cat{X}$. By Theorem~\ref{main:C} there is an
algebra map $Q\to R$. It is a nonzero map from the simple regular
right $Q$-module to $R$ by restriction, and $|Q|=|R|$. Thus
$Q\simeq R$ as algebras. By Theorem~\ref{main:C}(ii),
$T(Q)\simeq T(R)\simeq L$ as right $L$-comodule algebras.
This proves Theorem~\ref{main:E}(i).

Now suppose $n=m$. By Theorem~\ref{main:D}, $T(Q)\simeq\CC^m$,
so $L\simeq\CC^G$ for a group $G$ of order $m$. The coproduct on
$\CC^G$ gives the regular action, proving Theorem~\ref{main:E}(ii).

\subsection{Odd order and inversion}
Assume $n=m$. At the minimum we have recovered a representation
category. To prove that it is pointed in odd order, we adapt
the formal codegree argument of \cite[Theorem 2.2]{Iz}.

\Needspace{11\baselineskip}
\begin{theorem}[Odd-order rigidity]\label{thm:odd}
If $\alpha=m$ and $m$ is odd, the group $G$ of the regular
action is abelian, and $\sigma$ acts by inversion on its
character group.
\end{theorem}
\begin{proof}
The tensor autoequivalence $\sigma$ induces a permutation of the
conjugacy classes of $G$, since the complexified representation
ring is their function algebra. Suppose a nonidentity class of
$g$ is fixed. Evaluation of characters at $g$ extends to a
one-dimensional representation of the fusion ring of $\D$ by
sending $X$ to $1$. Indeed, the mixed rule holds by invariance,
and the character of the regular representation $Q\simeq R$ vanishes there.
The dual of $XY$ is $Y^*X$, with value
$\overline{\chi_Y(g)}$. Thus the formal codegree
\cite[Section 2.3]{Os} is
\[
 2\sum_{Y\in\Irr(G)}|\chi_Y(g)|^2=2|C_G(g)|,
\]
using the two families of simples in
Theorem~\ref{main:C} and character orthogonality.
By \cite[Corollary 2.14]{Os} this divides $\dim(\D)$ in the ring
of algebraic integers. In Theorem~\ref{main:B}, $x$ is a unit
and $1+x^2=2+mx$ is nonzero modulo any prime over $2$, since $m$
is odd. This contradicts divisibility. Thus only the identity
class is fixed.

Under $\K\simeq\Rep(G)$ the fiber functor $T$ is the forgetful
functor. Since $\sigma$ preserves simple dimensions, choose a
linear natural isomorphism $T\sigma\simeq T$. Transporting the
action of the group algebra $\CC[G]=\End(T)$ and the tensor
constraint of $\sigma$ gives
a twisted automorphism of $\CC[G]$. By the existence assertion of
\cite[Proposition 3.1]{Dav} for groups of odd order, this is gauge
equivalent to a group automorphism $\theta$ with an invariant twist.
Gauge conjugation preserves traces and the twist changes only the
tensor constraint. Thus $\chi_{\sigma(Y)}(g)=\chi_Y(\theta(g))$,
choosing the pullback convention for $\theta$.
Since $\sigma^2$ fixes all simple classes, $\theta^2$ preserves
every conjugacy class.
Replace $\theta$ by an odd power so its order is a power of two,
without changing the class permutation.

Each conjugacy class has odd size. Hence $\theta^2$ fixes at least
one element of every class. Its fixed subgroup must be $G$, since
the conjugates of a proper subgroup cannot cover a finite group.
Indeed their number is at most its index and they all contain the
identity. Thus $\theta^2=1$, and $\theta$ fixes no nonidentity
element. The map $g\mapsto g^{-1}\theta(g)$ is injective by this
last property and therefore surjective. Every element in its image
is inverted by $\theta$. Consequently $G$ is abelian and $\theta$
is inversion, as asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:E}(iii)]
At the minimum in odd order, Theorem~\ref{thm:odd} identifies
the simple objects of $\K$ with the character group $\Gamma=\widehat G$
and the mixed rule with inversion. In \eqref{eq:quadraticK},
$Q\simeq R$ is then the sum of all those invertibles, each once. This
gives the required fusion rules. Conversely the $m$ invertibles
and the $m$ simples of dimension $t$ have sum of squared
dimensions $m(1+t^2)$.
\end{proof}

\Needspace{14\baselineskip}
\subsection{A tensor-square test in every order}
For the rest of this section assume $\D=\cat{X}$ and $n=m$,
with no restriction on $\alpha$ or on the parity of $m$.
First we determine what the length of $X^2$ forces. Duality
then decides whether the mixed rule is inversion.

\begin{prop}[Maximum length]\label{prop:length}
One has $\ell(X^2)\le m+1$. Equality holds if and only if the
simples of $\D$ and their products have the following form, for an
abelian group $\Gamma$ of order $m$ and an automorphism $\tau$ of
$\Gamma$ with $\tau^2=1$,
\begin{equation}\label{eq:free}
 \Irr(\D)=\Gamma\sqcup \Gamma X,\qquad
 Xg\simeq\tau(g)X,\qquad
 X^2\simeq\one\oplus\bigoplus_{g\in\Gamma}gX .
\end{equation}
Here $\Gamma$ consists of invertibles, and the pointed subcategory has
trivial associator class. In this case $\alpha=m$.
\end{prop}
\begin{proof}
The second coordinate of $X^2-\one$ is $m$. By
Corollary~\ref{cor:complement},
\[
 m=\sum_{Y\ne\one}[X^2:Y]b_Y
 \ \ge\ \sum_{Y\ne\one}[X^2:Y]=\ell(X^2)-1 .
\]
At maximum length every nonunit constituent has $b_Y=1$.
By the same corollary each occurs once and is of the form $gX$.

The objects $gX$ for distinct invertibles are distinct since the
only integral summand of $X^2$ is $\one$. Moreover
\[
 [X^2:gX]=[gX\otimes A:\Zr]=[g\Zr:\Zr].
\]
In the last equality the summand $gA$ cannot be $\Zr$.
The $m$ labels occurring therefore form the stabilizer subgroup
$\Gamma$ of $\Zr$. Duality gives $X \Gamma=\Gamma X$ as sets of simples.
Sliding past $X$ defines a group automorphism $\tau$ and comparing
the invertible summands of $X^2g$ and $\tau^2(g)X^2$ gives
$\tau^2=1$. These objects are closed under products and duals, and
all occur in powers of $X$. This proves the rules and gives
$\FP(\D)=m(1+t^2)$.

Theorem~\ref{main:E}(ii) now identifies the pointed subcategory
$\K$ with $\Rep(G)$. The automorphism $\tau$ is the action of
$\sigma$ on its simple classes, by \eqref{eq:quadraticK}. Since it is pointed, $G$ is abelian
and the category is tensor equivalent to $\vct_{\widehat G}$ with
trivial associator. Thus $\Gamma\simeq\widehat G$ is abelian.
The converse length assertion is immediate.
\end{proof}

\begin{cor}[Recognition by the tensor square]\label{cor:square}
For every $m>0$, the pair $(\D,X)$ has the
Haagerup--Izumi fusion rules if and only if $\ell(X^2)=m+1$ and
all noninvertible simples are self-dual. Its pointed subcategory
then has trivial associator class.
\end{cor}
\begin{proof}
Under \eqref{eq:free} we have $(gX)^*=Xg^{-1}=\tau(g^{-1})X$.
Since the labels are distinct, self-duality of all $gX$ is
equivalent to $\tau(g)=g^{-1}$ for every $g$. Apply
Proposition~\ref{prop:length} in both directions.
\end{proof}

\section{Algebra homomorphisms and the \texorpdfstring{$4442$}{4442} example}\label{sec:targets}

\subsection{The irrational endpoint}\label{sub:endpoint}
Let $\C$ be a complex fusion category, $A$ a separable algebra
and $B$ a connected separable algebra in $\C$. Put
\[
 m=\#\Maps(A,B)>0,\qquad t=\frac{m+\sqrt{m^2+4}}2 .
\]
The sharp spectral bound \cite[Theorem A]{EH} gives either
$|A|=m$ or $|A|\ge1+t$. Suppose $|A|=1+t$.
By \cite[Corollary 3.3]{EH} we have
$A=\one\oplus X$ for a simple self-dual $X$. The regular module
$r=B_B$ generates a rank-two module category $\M$ under
$\D=\cat{X}\subseteq\C$. Its other simple $s$ satisfies
\eqref{eq:actionX} with this same $m$. Thus $t=|X|$ and $n=m$,
since the algebra maps are precisely the left $A$-actions on $r$.
In particular,
Theorem~\ref{main:A} applies, and for integral $\alpha$ we obtain
the quantum permutation action of Theorem~\ref{main:D}.
The constructions in \cite[Section 4]{EH} give examples for every
positive odd $m$ and for $m=2,4,6,8,10$.

Conversely, suppose \eqref{eq:actionX} holds, $\D=\cat{X}$ and
$A=\one\oplus X$ is a connected separable algebra with $n=m$.
Take $B=\iEnd_{\M}(r)$ in $\D$. Algebra maps from $A$ to $B$ correspond to the left
actions on $r$ by the representing property and composition.
Thus $\#\Maps(A,B)=m$ and $|A|=1+t$.

\subsection{The canonical target}
For an ambient target $B$ as above, let $B_{\D}$ be the sum of
the isotypic components of $B$ belonging to $\D$. It is a subalgebra
by tensor closure, and every morphism from an object of $\D$ to
$B$ factors uniquely through it.

\begin{cor}[The target at minimum dimension]\label{cor:canonical}
At $|A|=1+t$ one has $|B|\ge |B_{\D}|=\alpha t^2$.
If $\alpha=m$, the isomorphism class of $B_{\D}$ depends only
on $A$. More precisely, for the algebra $Q$ of Theorem~\ref{main:C},
\[
 B_{\D}\simeq\iEnd_{\D_Q}(X\otimes Q).
\]
For a fixed source admitting such a realization, another connected
separable target attains the same count exactly when its
$\D$-subalgebra is isomorphic to the displayed algebra.
\end{cor}
\begin{proof}
For $Y\in\D$, free adjunction identifies $\Hom_{\D}(Y,B_{\D})$
with $\Hom_{\M}(Y\otimes r,r)$ compatibly with composition.
Hence $B_{\D}\simeq\iEnd_{\M}(r)$ as algebras, and
\eqref{eq:ends} gives the dimension formula. Under $\M\simeq\D_R$
the object $r$ corresponds to $X\otimes R$.
At the minimum, Theorem~\ref{main:E}(i) identifies $R$
with the internal end $Q$ constructed from $A$ alone. Conversely
every map from $A$ factors through $B_{\D}$, so the isomorphism
class of this subalgebra fixes the count.
\end{proof}

\Needspace{14\baselineskip}
\subsection{Two realizations on four points}\label{sub:four}
The restriction matrix in Lemma~\ref{lem:columns} and the action
matrix in \eqref{eq:actionX} can both remain unchanged under
equivariantization even when the normalized dimension triples.

\begin{prop}\label{prop:4442}
At $m=4$ there is a pair attaining $|A|=1+t$ for which
$\D$ is the even part of the $4442$ subfactor. It has $\alpha=12$
and $\ell(X^2)=3$.
\end{prop}
\begin{proof}
Let $\HH$ be the generalized Haagerup category for
$\Gamma=C_2^2$ of \cite[Theorem 9.4]{Iz}. A cyclic group of
order three acts by cycling the three nonidentity invertibles and
fixing $\rho$. Its equivariantization is the $4442$ even part
\cite[Section 7]{GI}. In that category there is a lift $X$ of
$\rho$ with a Q-system $A=\one\oplus X$ \cite[Theorem 8.5(3)]{Iz}. With $g$ an invertible
of order three and $V$ the simple on the three-element orbit,
Izumi's calculation immediately before \cite[Corollary 9.5]{Iz}
gives
\begin{align*}
 V^2&\simeq\one\oplus g\oplus g^2\oplus 2V,\\
 X^2&\simeq\one\oplus X\oplus VX,\\
 (VX)X&\simeq V\oplus3VX\oplus X\oplus gX\oplus g^2X .
\end{align*}
Thus $X$ generates all eight simples. Their dimensions are
$1,1,1,3$ and $t,t,t,3t$, so $\alpha=12$. Since
$|VX|\ne|X|$, the invertibles cannot act transitively
on the noninvertible simples.

We construct the module category directly in $\HH$. Let $A_0$
be the underlying algebra of $A$ and write
$A_0\otimes\rho\simeq A_0\oplus Z_0$ as left $A_0$-modules.
The underlying object of $Z_0$ is $\bigoplus_{h\in\Gamma}\rho h$.
The free module contains
$A_0$ once and its endomorphism space has dimension
$1+[\rho^2:\rho]=2$, so $Z_0$ is simple. For every $h\in\Gamma$,
$Z_0h$ is simple and its carrier contains $\rho$. By free
adjunction it occurs in $A_0\otimes\rho$. Its dimension excludes
$A_0$, whence $Z_0h\simeq Z_0$.

Let $Q_0$ be the internal end of $Z_0$ for the right action of the
pointed subcategory. It is connected separable with underlying
object $\bigoplus_{h\in\Gamma}h$, and $Z_0$ is an
$(A_0,Q_0)$-bimodule. In $(\HH)_{Q_0}$ the free modules $s=Q_0$
and $r=\rho Q_0$ are distinct simples by adjunction. Similarly
$hQ_0\simeq Q_0$ for all $h\in\Gamma$. Thus every free module
is a sum of copies of $s,r$, and $\rho r\simeq s\oplus4r$.
The inclusion of $\rho$ into the underlying object of $Z_0$
induces a nonzero right module map $r\to Z_0$, an isomorphism
by equality of dimensions. This gives one left $A_0$-action on
$r$, hence four by Corollary~\ref{cor:deficit}.

Restrict along the forgetful tensor functor $\HH^{C_3}\to\HH$.
The objects $s,r$ and the equations for the actions are unchanged.
The internal end $B$ of $r$ for this restricted action therefore
represents four algebra maps from $A$, with $|A|=1+t$.
\end{proof}

In both columns of Table~\ref{tab:four}, $n=m=4$, so the restriction
matrices $F$ agree. Theorem~\ref{main:A} gives $c=0$ and $e=\alpha/4$.
Thus $(e,c)=(1,0)$ for $\HH$ and $(3,0)$ for $4442$. In the first
case $H_P$ is simple, and in the second it is a sum of three distinct
simples. The corresponding target dimensions are $4t^2$ and $12t^2$
by Corollary~\ref{cor:canonical}.

The rule $X^2\simeq\one\oplus XQ$ determines the underlying object
of $Q$ in each category. In $\HH$ the integral subcategory has the fusion
rules of $\vct_{\Gamma}$ and $Q_0$ is the sum of all four invertibles. For $4442$ we have $Q\simeq\one\oplus V$
as objects, since $V$ is the unique three-dimensional
simple of $\K$ and hence $\sigma(V)\simeq V$. The three invertibles
and $V$ have the fusion rules of $\Rep(A_4)$. Both coactions are
transitive on four points, even though in the second example the
invertibles have several orbits on the noninvertible simples.

\section{Further questions}\label{sec:further}

Assume $\D=\cat{X}$. Which lists of block sizes in
Theorem~\ref{main:C} occur? In particular, is there a realization
with integral $\alpha$ and $0<n<m$, so that $T(Q)$ has both a
scalar block and a block of size greater than one?

In the remaining questions we take $n=m$, allowing $\alpha$ to
be nonintegral.

\subsection{The global dimension spectrum}
For a fixed $m>0$, which pairs $(e,c)$ in \eqref{eq:mainidentity}
occur? Must $c$ always vanish, so that the reconstruction of
Theorem~\ref{main:D} applies to every such action?
Can $\alpha=2m$ occur, with $H_P$ the sum of $\Zr$ and one other
simple? For which orders can one attain $3m$?

\subsection{Quantum permutation groups}
Which transitive coactions of finite-dimensional Hopf quotients of
$A_s(m,\CC)$ arise from Theorem~\ref{main:D}? Can the reconstructed
Hopf algebra $L$ be noncommutative? In particular, which coactions
with $\dim L=2m$ or $3m$ can be realized by a rank-two module
category and a connected separable source $\one\oplus X$?

\subsection{A converse to reconstruction}
Given such a transitive coaction on $\CC^m$, let $Q$ denote the
resulting algebra in $\K=\operatorname{Comod}(L)$. What further
conditions on $Q$ and a tensor autoequivalence $\sigma$ of $\K$
allow one to construct a fusion category with the products
\eqref{eq:quadraticK}? When does this construction also supply
the rank-two action \eqref{eq:actionX} and an algebra $\one\oplus X$
with $m$ left actions on $r$?

\subsection{Quotients of minimum dimension}
Does every such rank-two action admit a dominant
tensor functor $\D\to\D_0$ with $\FP(\D_0)=m(1+t^2)$ through
which the rank-two action factors, as in
Proposition~\ref{prop:4442}? When $\alpha$ is integral, can the
coaction in Theorem~\ref{main:D} detect such a factorization?
If these quotients exist, are any two related by a tensor
equivalence compatible with the chosen actions?

\subsection{Recognition in even order}
For even $m$, does $\alpha=m$ still force the Haagerup--Izumi
fusion rules? In the notation of Theorem~\ref{main:E},
must $G$ be abelian, and must $\sigma$ act on its characters by
inversion? Which remaining even orders admit the quadratic endpoint?

\section*{Acknowledgements}
The author used OpenAI's ChatGPT and Codex to explore the problem,
develop and check the arguments, search the literature, and draft
and revise the manuscript.

\end{document}